\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\X}{\mathcal X}
\newcommand{\scm}{\mathcal C}

\title{The sharp gap in the Aluthge bound for weighted cyclic shifts}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(q_m\) be the square of the optimal amplification factor for the
Frobenius norm of the self-commutator under the usual Aluthge transform
on weighted cyclic shifts of size \(m+1\). We determine how fast \(q_m\)
approaches its limit \(q\). The associated half-line quotient has a
unique nondecreasing maximizer \(x\) with \(x_0=0\), \(x_1>0\) and
\(x_i\to1\). It is strictly increasing, and its increments satisfy
\(x_i-x_{i-1}=Ar^{i-1}+O(r^{2i})\), where \(A>0\) and
\(r=2q-1-2\sqrt{q(q-1)}\). For both parities of \(m\) we obtain
\[
 q-q_m\sim (r^{-1}-r)\frac{A^2}{D}\,r^m,
 \qquad D=\sum_{i\ge1}(x_i^2-x_{i-1}^2)^2.
\]
A scalar Bellman equation decomposes the deficit into nonnegative
terms. For large \(m\) these terms force two long monotone portions
in every maximizing path and quantify the cost of joining them.
\end{abstract}


\section{Introduction}

For a complex square matrix \(W=U|W|\) in polar form, write
\[
 \Delta(W)=|W|^{1/2}U|W|^{1/2},
 \qquad \scm(W)=W^*W-WW^*.
\]
Here \(\Delta(W)\) is the usual Aluthge transform \cite{Aluthge1990},
and the self-commutator \(\scm(W)\) vanishes exactly when \(W\) is
normal. The contractivity conjecture of Huang and Tam
\cite[Conjecture~3.3]{HuangTam2007} for the family of
\(\lambda\)-Aluthge transforms would imply
\(\|\scm(\Delta(W))\|_F\le\|\scm(W)\|_F\) for the usual transform.
Zhang \cite{Zhang2026} gave a counterexample to this inequality.
How much can the Frobenius norm of the self-commutator increase in
one step?

We consider weighted cyclic shifts of size \(n=m+1\), where \(m\ge2\).
In the standard basis, let \(W\mathbf e_i=w_i\mathbf e_{i+1}\) with
indices taken modulo \(n\), and set \(y_i=|w_i|\). The moduli of the
weights of \(\Delta(W)\) are \(\sqrt{y_i y_{i+1}}\). Both
self-commutators are diagonal, with entries
\[
 \scm(W)_{ii}=y_i^2-y_{i-1}^2,\qquad
 \scm(\Delta(W))_{ii}=y_i(y_{i+1}-y_{i-1}).
\]
When one weight vanishes we may place it at \(y_0=y_n=0\), cutting
the cycle into a path. Thus for \(y=(y_0,\ldots,y_n)\) with these
boundary values and \(y_i\ge0\), define
\begin{equation}\label{eq:finite}
 \begin{aligned}
 D_n(y)&=\sum_{i=1}^{n}(y_i^2-y_{i-1}^2)^2,\\
 N_n(y)&=\sum_{i=1}^{n-1}y_i^2(y_{i+1}-y_{i-1})^2,
 \qquad q_m=\max_{y\ne0}\frac{N_n(y)}{D_n(y)}.
 \end{aligned}
\end{equation}
The maximum exists because the quotient is homogeneous of degree zero
and \(D_n\) is positive on the compact set \(\max_i y_i=1\).

Nicolas \cite[Theorem~7.5]{Nicolas2026} proved that this restriction to
paths gives the optimal factor over all weighted cyclic shifts of the
given size. In his notation,
\[
 B_m=\sup_{\scm(W)\ne0}
 \frac{\|\scm(\Delta(W))\|_F}{\|\scm(W)\|_F}=\sqrt{q_m},
\]
where \(W\) ranges over such shifts. Nicolas proved strict growth of
\(B_m\) and identified \(B_\infty^2=\lim_m q_m\) with a supremum on
the half-line \cite[Proposition~11.1, Theorem~11.2 and
Corollary~11.3]{Nicolas2026}. The class and functionals for this
supremum are
\begin{align*}
 \X&=\{x=(x_i)_{i\ge0}: 0=x_0\le x_1\le\cdots,\ \lim_{i\to\infty}x_i=1\},\\
 D_\infty(x)&=\sum_{i\ge1}(x_i^2-x_{i-1}^2)^2,\qquad
 N_\infty(x)=\sum_{i\ge1}x_i^2(x_{i+1}-x_{i-1})^2.
\end{align*}
The differences of squares are nonnegative and sum to one, so
\(0<D_\infty(x)\le1\). The spans \(x_{i+1}-x_{i-1}\) belong to
\([0,1]\) and sum to at most two, giving \(N_\infty(x)\le2\).

Problem~12.3 of \cite{Nicolas2026} asks about attainment on the
half-line. The accompanying formal linearization predicts a geometric
decay rate for the increments of an extremizer. We prove attainment
and uniqueness, justify the predicted rate, and express the leading
finite-size correction in terms of the extremizer.

\begin{theorem}\label{thm:main}
The constants in \eqref{eq:finite} satisfy
\[
 q:=\lim_{m\to\infty}q_m
   =\max_{x\in\X}\frac{N_\infty(x)}{D_\infty(x)}
   \in(5/4,3/2).
\]
There is a unique maximizer \(x\) with \(x_1>0\). It is strictly
increasing, and every other maximizer is obtained by inserting
finitely many initial zeros. Set
\[
 r=2q-1-2\sqrt{q(q-1)},\qquad D=D_\infty(x).
\]
There exists \(A\in(0,\infty)\) such that
\begin{equation}\label{eq:tail}
 x_i-x_{i-1}=A r^{i-1}+O(r^{2i})\qquad(i\to\infty).
\end{equation}
The two parities of \(m\) give the same limit
\begin{equation}\label{eq:gap}
 \lim_{m\to\infty}\frac{q-q_m}{r^m}
   =(r^{-1}-r)\frac{A^2}{D}\in(0,\infty).
\end{equation}
\end{theorem}

In terms of the amplification factor itself, division by
\(B_\infty+B_m\) gives
\[
 B_\infty-B_m\sim\frac{(r^{-1}-r)A^2}{2\sqrt q\,D}\,r^m .
\]

The proof starts from \eqref{eq:finite} and also establishes the
half-line characterization of the limit. The key variable on an
increasing path is the ratio of the most recent increment to the
current height. In Section~\ref{sec:bellman} we construct a value
function of this ratio with a quadratic bound on the loss from each
suboptimal step. Section~\ref{sec:runs} applies this bound to every
monotone run and determines the half-line maximizer. In
Section~\ref{sec:trial} we join two copies of that maximizer, adjusting
their last few increments. An even number of edges allows a common
peak, while an odd number allows a flat edge at the peak. The two
choices incur different costs. Sections~\ref{sec:structure}
and~\ref{sec:lower} give a matching lower bound for arbitrary
maximizers, without assuming symmetry or a single peak.

\section{A scalar Bellman equation}\label{sec:bellman}

We first determine a parameter \(Q\) from a boundary condition on
the value function. We will identify \(Q\) with \(q\) in
Section~\ref{sec:trial}. For \(\lambda\in[5/4,3/2]\) put
\[
 a=4\lambda-2,\qquad b=\lambda-1,\qquad
 \rho=\frac{a-\sqrt{a^2-4}}{2}.
\]
Then \(3\le a\le4\), \(a=\rho+\rho^{-1}\) and
\(2-\sqrt3\le\rho<2/5\). With \(d_i=y_i-y_{i-1}\), expansion gives
\begin{equation}\label{eq:edges}
 \lambda D_n(y)-N_n(y)
 =\sum_{i=1}^n(a y_{i-1}y_i+b d_i^2)d_i^2
   -2\sum_{i=1}^{n-1}y_i^2d_id_{i+1}.
\end{equation}
Indeed, \(y_{i+1}-y_{i-1}=d_i+d_{i+1}\), and the coefficient of
\(d_i^2\) is \(\lambda(y_i+y_{i-1})^2-y_i^2-y_{i-1}^2\).
The same expansion holds on a bounded nondecreasing half-line
starting at zero, since summability of the increments ensures
absolute convergence.

Suppose an edge of increment \(sy\), with \(0\le s\le1\), ends at
height \(y>0\). If the next increment is \(ty\) with \(t\ge0\),
its edge term and its interaction
with the preceding edge contribute \(y^4(P(t)-2st)\), where
\[
 P(t)=a(1+t)t^2+b t^4,\qquad \sigma(t)=\frac{t}{1+t}.
\]
The new height is \((1+t)y\) and the new relative increment is
\(\sigma(t)\). To compensate for the possible negative contribution
of later edges we seek a function \(V\) such that
\[
 y^4(P(t)-2st) \ge
 ((1+t)y)^4 V(\sigma(t))-y^4V(s)
\]
with equality at one choice of \(t\) for each \(s\). Initially
restrict \(t\) to \([0,1]\). The quadratic approximation at zero
suggests \(V_0(s)=\rho s^2\), since
\(\max_{t\ge0}\{2st-(a-\rho)t^2\}=\rho s^2\).
For \(0\le s\le1\) iterate
\begin{equation}\label{eq:iteration}
 F_j(t)=P(t)-(1+t)^4V_j(\sigma(t)),\qquad
 V_{j+1}(s)=\max_{0\le t\le1}\{2st-F_j(t)\}.
\end{equation}

\begin{lemma}\label{lem:value}
The functions \(V_j\) converge uniformly in \((\lambda,s)\) to a
continuous function \(V=V_\lambda\), convex in \(s\), with \(V(0)=0\).
It satisfies
\begin{equation}\label{eq:bellman}
 V(s)=\max_{0\le t\le1}\{2st-P(t)+(1+t)^4V(\sigma(t))\}.
\end{equation}
The maximizer \(T(s)\) is unique and continuous in \(s\).
For an absolute constant \(c>0\) we have the uniform estimates
\begin{equation}\label{eq:value}
 \begin{aligned}
 cs&\le T(s)\le\rho s,& T(s)&=\rho s+O(s^2),\\
 cs^2&\le V(s)\le\rho s^2,& V(s)&=\rho s^2+O(s^3).
 \end{aligned}
\end{equation}
Define the residual for \(0\le s\le1\) and \(t\ge0\) by
\begin{equation}\label{eq:residual}
 R(s,t)=V(s)+P(t)-(1+t)^4V(\sigma(t))-2st .
\end{equation}
For \(0\le t\le1\),
\begin{equation}\label{eq:quadratic}
 \frac{(t-T(s))^2}{\rho}
 \le R(s,t)
 \le \bigl(\rho^{-1}+20\max\{t,T(s)\}\bigr)(t-T(s))^2.
\end{equation}
\end{lemma}

\begin{proof}
We first show by induction that \(V_j\) is twice continuously
differentiable, with one-sided derivatives at the endpoints, and that
\begin{equation}\label{eq:induction}
 V_j(0)=V_j'(0)=0,\qquad
 0\le V_j''(s)\le2\rho,\qquad 2\rho-V_j''(s)\le10s .
\end{equation}
This holds for \(V_0\). Writing \(u=\sigma(t)\), we obtain
\begin{align*}
 F_j''(t)={}&2a+6at+12bt^2-12(1+t)^2V_j(u)\\
            &\quad-6(1+t)V_j'(u)-V_j''(u).
\end{align*}
The induction hypothesis gives \(0\le V_j(u)\le\rho u^2\) and
\(0\le V_j'(u)\le2\rho u\). Consequently
\[
 F_j''(t)-2/\rho
 \ge (6a-12\rho)t+(12b-12\rho)t^2
 \ge (18-24\rho)t .
\]
For the upper bound use \(2\rho-V_j''(u)\le10u\le10t\) and
\(6a+12b+10\le40\). This proves
\begin{equation}\label{eq:curvature}
 2/\rho\le F_j''(t)\le 2/\rho+40t,\qquad 0\le t\le1.
\end{equation}
Since \(F_j(0)=F_j'(0)=0\), the unique maximizer \(T_j(s)\) in
\eqref{eq:iteration} solves \(F_j'(T_j(s))=2s\) and satisfies
\begin{equation}\label{eq:tj}
 \frac{2s}{2/\rho+40}\le T_j(s)\le\rho s<1.
\end{equation}
Differentiation gives
\[
 V_{j+1}'(s)=2T_j(s),\qquad
 V_{j+1}''(s)=\frac{4}{F_j''(T_j(s))}.
\]
The two zero conditions follow from \(T_j(0)=0\), and
\[
 0\le2\rho-V_{j+1}''(s)
 \le40\rho^2 T_j(s)\le40\rho^3s\le10s .
\]
This proves \eqref{eq:induction}.

To compare \(V_{j+k}\) and \(V_j\), expand both recursions for \(j\)
steps. Their terminal functions are \(V_k\) and \(V_0\), respectively.
Along a maximizing sequence for either recursion, the successive states
starting at \(s_0=s\) satisfy
\[
 s_{i+1}=\sigma(t_i)\le t_i\le\rho s_i,\qquad
 \prod_{i=0}^{j-1}(1+t_i)^4
 \le \exp\bigl(4\rho/(1-\rho)\bigr).
\]
Evaluating the same sequence in both recursions cancels all terms
except the terminal values multiplied by this product. Using the
maximizing sequence of each recursion in turn gives
\begin{align*}
 |V_{j+k}(s)-V_j(s)|
 &\le e^{4\rho/(1-\rho)}
       \sup_{0\le v\le\rho^j}|V_k(v)-V_0(v)|\\
 &\le e^{4\rho/(1-\rho)}\rho^{2j+1},
\end{align*}
since both terminal functions lie between \(0\) and \(\rho v^2\).
This bound tends to zero uniformly in \(\lambda\). Each iterate is
jointly continuous by compactness of the interval of maximization.
Continuity and convexity in \(s\) therefore pass to the limit, as
does \eqref{eq:iteration} since \((1+t)^4\le16\) on this interval.

Taylor's formula at \(T_j(s)\) and \eqref{eq:curvature} bound
\(V_{j+1}(s)+F_j(t)-2st\) between the two sides of
\eqref{eq:quadratic} with \(T_j\) in place of \(T\).
For fixed \(s\), every cluster point of \(T_j(s)\) maximizes
\eqref{eq:bellman} by uniform convergence. Passing to the limit
along that subsequence in the lower bound shows that the residual
can vanish only at this cluster point. Hence \(T_j(s)\to T(s)\)
and both bounds in \eqref{eq:quadratic} hold. Compactness and
uniqueness give continuity of \(T\).
Finally \eqref{eq:curvature} gives
\(2s=2T_j(s)/\rho+O(T_j(s)^2)\). Using \eqref{eq:tj} and integrating
\(V_{j+1}'=2T_j\) proves \eqref{eq:value} in the limit.
\end{proof}

An edge from zero to \(y>0\) has cost \(b y^4\) and relative
increment one. To cancel this initial cost we choose \(\lambda\)
so that
\begin{equation}\label{eq:root}
 V_\lambda(1)=\lambda-1 .
\end{equation}
The function \(V_0(s)\) is nonincreasing in \(\lambda\), and
\eqref{eq:iteration} preserves this property since \(P(t)\) is
nondecreasing in \(\lambda\). Thus the left side of \eqref{eq:root}
is nonincreasing. At \(\lambda=5/4\), taking \(t=1/4\) in
\eqref{eq:bellman} gives
\[
 V_{5/4}(1)\ge \frac12-\frac{15}{64}-\frac{1}{1024}>\frac14.
\]
At \(\lambda=3/2\) we have \(V_{3/2}(1)\le\rho<1/2\). Continuity
from Lemma~\ref{lem:value} now yields a unique solution \(Q\in(5/4,3/2)\).

Henceforth we evaluate \(a,b,P,V,T,R\) at \(\lambda=Q\) and write
\[
 r=\rho(Q)=2Q-1-2\sqrt{Q(Q-1)},\qquad h=r^{-1}-r .
\]
Convexity and \eqref{eq:root} yield \(V(s)\le bs\) on \([0,1]\).
Substitution in \eqref{eq:residual} gives, for \(t\ge1\),
\begin{equation}\label{eq:large}
 \begin{aligned}
 R(s,t)&\ge (a-3b)(t^2+t^3)-(b+2)t\\
       &=(Q+1)(t^2+t^3-t)\ge(Q+1)t^3 .
 \end{aligned}
\end{equation}
Thus the maximum in \eqref{eq:bellman} is unchanged if all
\(t\ge0\) are allowed.

\section{Monotone runs and the half-line extremizer}\label{sec:runs}

For a finite path let \(E(y)=QD_n(y)-N_n(y)\). A \emph{run} is a
maximal block of consecutive increments of the same strict sign.
A zero increment breaks a run. Reverse every descending run so that
each run is written in the form
\[
 z_0<z_1<\cdots<z_L,\qquad
 e_i=z_i-z_{i-1},\quad s_i=\frac{e_i}{z_i},\quad
 t_i=\frac{e_{i+1}}{z_i}\quad(i<L),
\]
where \(e_i,s_i\) are also defined for \(i=L\). Reversal preserves
the sum of the edge terms and the interactions internal to the run
in \eqref{eq:edges}. Denote this sum by \(E_{\mathrm{run}}(z)\).

\begin{lemma}\label{lem:run}
For each oriented run,
\begin{equation}\label{eq:run}
 \begin{aligned}
 E_{\mathrm{run}}(z)
   &=B(z_0,z_1)+\sum_{i=1}^{L-1}z_i^4 R(s_i,t_i)+z_L^4 V(s_L),\\
 B(z_0,z_1)&=(a z_0z_1+b e_1^2)e_1^2-z_1^4V(s_1).
 \end{aligned}
\end{equation}
There is a constant \(c_0>0\) such that
\begin{equation}\label{eq:first}
 B(0,z_1)=0,\qquad B(z_0,z_1)\ge c_0 z_0z_1 e_1^2 .
\end{equation}
The total deficit is
\begin{equation}\label{eq:decomposition}
 E(y)=\sum_{\mathrm{runs}}E_{\mathrm{run}}(z)
       +2\sum_{\substack{1\le i<n\\d_i d_{i+1}<0}}
                   y_i^2|d_i d_{i+1}|.
\end{equation}
In particular \(q_m<Q\) for every \(m\).
\end{lemma}

\begin{proof}
Since \(\sigma(t_i)=s_{i+1}\) and \(z_i(1+t_i)=z_{i+1}\),
the cost of edge \(i+1\) together with its interaction with edge \(i\)
equals
\[
 z_i^4(P(t_i)-2s_it_i)
 =z_i^4 R(s_i,t_i)-z_i^4 V(s_i)+z_{i+1}^4V(s_{i+1}).
\]
Summation and addition of the first edge give \eqref{eq:run}.
When \(z_0=0\) we have \(s_1=1\) and \(V(1)=b\). In general, setting
\(s=s_1\) gives
\[
 B(z_0,z_1)/z_1^4=a(1-s)s^2+bs^4-V(s).
\]
For \(s\le1/2\), the bound \(V(s)\le r s^2\) gives a lower bound
of \((a/2-r)s^2\). For \(s\ge1/2\), use \(V(s)\le bs\) to obtain
\begin{align*}
 B(z_0,z_1)/z_1^4
 &\ge s(1-s)\bigl(as-b(1+s+s^2)\bigr)\\
 &\ge (a-7b/2)(1-s)s^2,
\end{align*}
since \(1/s+1+s\le7/2\) on this interval. Both coefficients are
positive, and \(z_1^4(1-s)s^2=z_0z_1e_1^2\), proving \eqref{eq:first}.

In \eqref{eq:edges} every nonzero interaction omitted from the run
sums comes from adjacent increments of opposite signs. This gives
\eqref{eq:decomposition}. All terms in \eqref{eq:run} are nonnegative
by \eqref{eq:quadratic}, \eqref{eq:large} and \eqref{eq:first}.
Each run has a strictly positive terminal term by \eqref{eq:value}.
Every nonzero finite path has a run, so the attained maximum is
strictly below \(Q\).
\end{proof}

\begin{proposition}\label{prop:profile}
The maximum of \(N_\infty/D_\infty\) on \(\X\) is \(Q\).
After removal of initial zeros its maximizer is unique and strictly
increasing. Its increments satisfy \eqref{eq:tail} with \(A>0\)
and \(r=\rho(Q)\).
\end{proposition}

\begin{proof}
Removing initial zeros from a profile \(z\in\X\) leaves both sums
unchanged. Once \(z_1>0\), the telescoping identity in
\eqref{eq:run} applies to the first \(L\) edges even if some later
increments vanish. Its left side consists of the first \(L\) edge
terms and their internal interactions. It tends to the infinite
deficit by absolute convergence. The terminal term is bounded by
\(r z_L^2 e_L^2\to0\), and the first term vanishes. We conclude that
\begin{equation}\label{eq:infinite}
 QD_\infty(z)-N_\infty(z)=\sum_{i\ge1} z_i^4 R(s_i,t_i)\ge0 .
\end{equation}
By \eqref{eq:quadratic} and \eqref{eq:large}, equality in
\eqref{eq:infinite} holds precisely when
\begin{equation}\label{eq:orbit}
 e_{i+1}=z_i T(e_i/z_i)\qquad(i\ge1).
\end{equation}
Starting with \(z_0=0\) and \(z_1=1\), this recursion gives
\(0<e_{i+1}\le r e_i\) by \eqref{eq:value}. Hence \(z_i\) has a
finite positive limit. Dividing by that limit yields a strictly
increasing profile \(x\in\X\) attaining equality. Changing the first
positive height scales the whole solution of \eqref{eq:orbit}, so
normalization at infinity fixes it uniquely.

Define \(p(0)=r\) and \(p(s)=T(s)/s\) for \(0<s\le1\). This function
is continuous, and \eqref{eq:value} implies
\begin{equation}\label{eq:p}
 0<c\le p(s)\le r,\qquad 0\le\log\frac{r}{p(s)}\le Cs
 \qquad(0\le s\le1).
\end{equation}
Here and below \(C\) denotes a positive constant independent of the
path length and may change from line to line. Write
\(f_i=x_i-x_{i-1}\). Since \(f_i\le x_1r^{i-1}\) and \(x_i\ge x_1\),
we have \(f_i/x_i\le r^{i-1}\). Thus
\begin{equation}\label{eq:amplitude}
 \frac{f_i}{r^{i-1}}
 = x_1\prod_{j=1}^{i-1}\frac{p(f_j/x_j)}{r}
 \longrightarrow
 A:=x_1\prod_{j=1}^{\infty}\frac{p(f_j/x_j)}{r}>0 .
\end{equation}
Indeed, \eqref{eq:p} bounds the sum of absolute logarithms starting
at \(j=i\) by \(Cr^{i-1}/(1-r)\). Exponentiation gives
\(f_i/r^{i-1}=A(1+O(r^{i-1}))\), which proves \eqref{eq:tail}.
\end{proof}

\section{Trial paths and the upper bound on the gap}\label{sec:trial}

Keep \(x,f_i,A\) from Proposition~\ref{prop:profile} and put
\(D=D_\infty(x)\). Write \(n=2L+g\), where \(g\in\{0,1\}\).
We take an increasing path \(0=z_0<\cdots<z_L\), insert \(g\) flat
edges at height \(z_L\), and return to zero along the reversed path.
Put \(\kappa=1\) if \(g=0\) and \(\kappa=0\) if \(g=1\).
When the two terminal edges meet, their signed increments are
\(e_L\) and \(-e_L\). Thus \eqref{eq:decomposition} gives exactly
\begin{equation}\label{eq:trialcost}
 \frac{E(y)}{2}=\sum_{i=1}^{L-1} z_i^4 R(s_i,t_i)
                 +z_L^4V(s_L)+\kappa z_L^2 e_L^2 .
\end{equation}
Following \(x\) all the way to \(L\) makes the sum zero. We can
lower the total cost by reducing \(e_L\) and spreading the resulting
deviation from \eqref{eq:orbit} over several preceding steps.

\begin{proposition}\label{prop:upper}
We have
\begin{equation}\label{eq:upper}
 \limsup_{m\to\infty}\frac{Q-q_m}{r^m}\le h\frac{A^2}{D}.
\end{equation}
In particular, \(q=\lim_{m\to\infty}q_m=Q\).
\end{proposition}

\begin{proof}
Fix \(J\ge1\) and \(0<\beta<1\), and take \(L>J\).
Write \(e_i=f_i+\eta_i\) with \(\eta_i=0\) for \(i\le L-J\).
To achieve \(\eta_L=-\beta f_L\), the deviations
\(\eta_{i+1}-r\eta_i\) must satisfy
\[
 \sum_{i=L-J}^{L-1}r^{L-1-i}(\eta_{i+1}-r\eta_i)=-\beta f_L .
\]
By equality in Cauchy--Schwarz, the choice minimizing their sum
of squares is
\begin{equation}\label{eq:forcing}
 \eta_{i+1}-r\eta_i=-\frac{\beta f_L}{S_J}r^{L-1-i}
 \quad(L-J\le i<L),\qquad S_J=\sum_{j=0}^{J-1}r^{2j}.
\end{equation}
Solving gives \(\eta_{L-k}=-\beta f_L r^k S_{J-k}/S_J\) for
\(0\le k<J\). As \(f_{i+1}\le r f_i\), we have
\(|\eta_i|\le\beta f_L<f_i\) on the modified edges. In particular
\(e_L=(1-\beta)f_L>0\), and all increments are positive.

Let \(L\to\infty\) with \(J,\beta,g\) fixed. Throughout the modified
part \(z_i\to1\), since the total modification is at most \(J\beta f_L\).
The unchanged prefix exhausts the half-line, and the last \(J\)
differences of squares tend to zero on each side. Hence
\begin{equation}\label{eq:trialden}
 D_n(y)\longrightarrow 2D.
\end{equation}
Only the last \(J\) transitions of \eqref{eq:trialcost} can have
nonzero residual. For \(L-J\le i\le L\) we have
\(e_i,f_i=O_J(f_L)\) by \eqref{eq:tail}. For \(i<L\) in this range
we therefore have \(t_i=O_J(f_L)<1\) for large \(L\). Using
\eqref{eq:value} for the modified path and \eqref{eq:orbit} for \(x\)
gives
\[
 e_{i+1}-z_iT(e_i/z_i)
 =\eta_{i+1}-r\eta_i+O_J(f_L^2).
\]
Both bounds in \eqref{eq:quadratic}, together with \(z_i\to1\), now give
\[
 z_i^4R(s_i,t_i)
 =r^{-1}(\eta_{i+1}-r\eta_i)^2+o_J(f_L^2).
\]
The subscript \(J\) indicates that the estimate is taken for fixed
\(J\) as \(L\to\infty\). The terminal term is
\(z_L^4V(s_L)=(r+o(1))e_L^2\) by \eqref{eq:value}. Since the sum
of squares in \eqref{eq:forcing} is \(\beta^2 f_L^2/S_J\),
\eqref{eq:trialcost} becomes
\begin{equation}\label{eq:triallimit}
 \frac{E(y)}{2f_L^2}
 =\frac{\beta^2}{rS_J}+(r+\kappa)(1-\beta)^2+o_J(1).
\end{equation}

We have \(m=2L+g-1\), so \(f_L^2/r^m\to A^2 r^{-1-g}\).
Using \(Q-q_m\le E(y)/D_n(y)\) and \eqref{eq:trialden}, first take
the upper limit in \eqref{eq:triallimit} for each \(g\), then let
\(J\to\infty\). As \(1/(rS_J)\to h\), this yields
\[
 \limsup_{L\to\infty}\frac{Q-q_{2L+g-1}}{r^{2L+g-1}}
 \le\frac{A^2 r^{-1-g}}{D}
       \bigl(h\beta^2+(r+\kappa)(1-\beta)^2\bigr).
\]
The minimizing value of \(\beta\) is
\[
 \frac{r+\kappa}{h+r+\kappa}
 =\begin{cases}
 r & (g=0),\\
 r^2 & (g=1).
 \end{cases}
\]
In both cases the minimum in parentheses is \(h r^{1+g}\).
This cancels the factor \(r^{-1-g}\) and proves \eqref{eq:upper}.
Since \(q_m<Q\) by Lemma~\ref{lem:run}, we obtain \(q_m\to Q\).
\end{proof}

\section{Structure of finite maximizers}\label{sec:structure}

For each \(m\) choose any maximizing path \(y\) with \(\max_i y_i=1\).
In what follows we suppress the dependence on \(m\) and write
\(E=E(y)\). Since \(D_n(y)\le n\), Proposition~\ref{prop:upper} gives
\begin{equation}\label{eq:small}
 E=(q-q_m)D_n(y)\le Cn r^m.
\end{equation}
We use the oriented runs of Section~\ref{sec:runs}. The factor
\(z_i^4\) in \eqref{eq:run} weakens the residual bound near height
zero. We therefore introduce a height threshold and an error bound
\[
 \delta=n^{-2},\qquad \xi=\frac{\sqrt E}{\delta}.
\]
By \eqref{eq:small}, \(\xi\) tends to zero faster than any inverse
power of \(n\). If \(z_i\ge\delta\) and \(i<L\), a step \(t_i\ge1\)
would contribute at least \((q+1)\delta^4\) by \eqref{eq:large},
which exceeds \(E\) for large \(n\). We may thus use
\eqref{eq:quadratic} at every such step. With
\(\epsilon_i=e_{i+1}-p(s_i)e_i\), we have
\begin{equation}\label{eq:errors}
 \begin{aligned}
 |\epsilon_i|&\le\frac{\sqrt{rE}}{z_i}\le\xi
       &&(i<L,\ z_i\ge\delta),\\
 e_L&\le\frac{C\sqrt E}{z_L}\le C\xi
       &&(z_L\ge\delta).
 \end{aligned}
\end{equation}
The second bound uses \(z_L^4V(s_L)\ge c z_L^2 e_L^2\).

\begin{lemma}\label{lem:two}
For all sufficiently large \(n\) exactly two runs contain an
increment of magnitude at least \(\delta\). In the original path
one is ascending and the other descending. In each oriented run
retain the edges from the first \(e_k\ge\delta\) through the last
edge. The two retained portions have lengths \(L_1,L_2\) satisfying
\[
 L_j\ge m/2-O(\log n)\qquad(j=1,2).
\]
Each portion starts at height \(o(1)\) and ends at height \(1-o(1)\)
in its increasing orientation. All discarded edges together have
total variation \(o(1)\).
\end{lemma}

\begin{proof}
Call a run large if it contains an increment of magnitude at least
\(\delta\). The combined variation of all other runs is at most
\(n\delta=o(1)\). Consider a large run of length \(L\) in increasing
orientation, and let \(k\) be as in the statement. We first show
that \(z_{k-1}=o(1)\) uniformly over these runs. If \(k=1\), then
\eqref{eq:first} gives \(z_0\le E/(c_0\delta^3)\) since
\(z_1\ge e_1\ge\delta\). If \(k>1\) and \(z_{k-1}\ge\delta\), then
\eqref{eq:errors} and \(e_{k-1}<\delta\) imply
\(e_k\le r\delta+\xi<\delta\), a contradiction. Thus \(z_{k-1}<\delta\)
in the latter case.

For \(k\le i\le L\), iteration of \eqref{eq:errors} gives
\begin{equation}\label{eq:decay}
 e_i\le r^{i-k} e_k+\frac{\xi}{1-r},\qquad
 s_i\le r^{i-k}+\frac{\xi}{(1-r)\delta},
\end{equation}
where the second estimate uses \(z_i\ge e_k\ge\delta\).
Hence \(\sum_{i=k}^L s_i\) is bounded uniformly in \(n\), since
\(n\xi/\delta\to0\). By \eqref{eq:p} there is \(c_1>0\) such that
\[
 \prod_{i=k}^{L-1}p(s_i)\ge c_1 r^{L-k}.
\]
Iterating the identity \(e_{i+1}=p(s_i)e_i+\epsilon_i\), the total
contribution of the errors to \(e_L\) is bounded by \(\xi/(1-r)\).
It follows from \eqref{eq:errors} that
\[
 c_1\delta r^{L-k}
 \le e_k\prod_{i=k}^{L-1}p(s_i)
 \le e_L+\frac{\xi}{1-r}\le C\xi .
\]
Using \eqref{eq:small} and \(\delta=n^{-2}\) gives
\(r^{L-k}\le C n^{9/2}r^{m/2}\). Taking logarithms proves
\(L-k+1\ge m/2-O(\log n)\).

The retained portions are disjoint in edges, so at most two can
fit among the \(n=m+1\) edges for large \(n\). Choose any vertex of
height one. The total upward variation before this vertex and the
total downward variation after it are each at least one. Since
the other runs have variation \(o(1)\), there must be a large
ascending run before the vertex and a large descending run after it.
A strict run cannot contain a maximum in its interior. Each of these
two runs therefore has variation at least \(1-o(1)\) and at most
one. The initial part of either oriented run before edge \(k\)
has variation at most \(z_{k-1}=o(1)\). This proves the claims
about the endpoints and the discarded variation.
\end{proof}

Relabel each retained portion starting at edge \(1\), and use
\(L\) for its length when considering either portion separately.
In these coordinates \(z_0\to0\), \(z_L\to1\), and
\eqref{eq:errors} and \eqref{eq:decay} apply from the first edge
with \(k=1\).

\begin{lemma}\label{lem:convergence}
On each retained portion, \(z_i\to x_i\) and \(e_i\to f_i\) for
every fixed \(i\ge1\). Moreover,
\begin{equation}\label{eq:den}
 D_n(y)\longrightarrow 2D .
\end{equation}
\end{lemma}

\begin{proof}
Summing \eqref{eq:decay} over the whole portion and over its tail gives
\begin{align*}
 1-o(1)=z_L-z_0&\le\frac{e_1+n\xi}{1-r},\\
 0\le z_L-z_K&\le\frac{r^K+n\xi}{1-r}\quad(1\le K\le L).
\end{align*}
In particular \(\liminf_{n\to\infty} e_1\ge1-r>0\). Along any subsequence on
which \(e_1\) converges, \eqref{eq:errors} and continuity of \(p\)
give convergence at each fixed index to the solution of
\eqref{eq:orbit} with that limiting first increment and initial
height zero. The second estimate shows that the limiting solution
tends to one. Proposition~\ref{prop:profile} identifies it with \(x\).
Compactness of the first increments then gives convergence along
the full sequence on both portions.

For each edge of the normalized path,
\((y_i^2-y_{i-1}^2)^2\le4|y_i-y_{i-1}|\). Thus the discarded
edges contribute \(o(1)\) to the denominator. The contribution
after edge \(K\) of each retained portion is at most
\(4(r^K+n\xi)/(1-r)\). Taking \(n\to\infty\) at fixed \(K\) and
then letting \(K\to\infty\) gives \eqref{eq:den}.
\end{proof}

\section{The lower bound from the terminal increments}\label{sec:lower}

For a fixed \(K\ge1\), write the recurrence on either retained portion
from edge \(K\) to its terminal edge \(L>K\) as
\[
 e_{i+1}=p(s_i)e_i+\epsilon_i .
\]
Keeping the coefficients of this particular path fixed, denote by
\(u\) the contribution of \(e_K\) to the terminal increment \(v\),
so that
\begin{equation}\label{eq:uv}
 u=e_K\prod_{i=K}^{L-1}p(s_i),\qquad v=e_L .
\end{equation}
The following estimate relates the cost of the accumulated errors
to the difference \(v-u\).

\begin{lemma}\label{lem:terminal}
For each fixed \(K\), on either portion we have
\begin{equation}\label{eq:transport}
 \frac{u}{r^{L-1}}\longrightarrow A,\qquad
 z_L^4V(s_L)=(r+o(1))v^2.
\end{equation}
For all sufficiently large \(n\),
\begin{equation}\label{eq:cost}
 \sum_{i=K}^{L-1}z_i^4 R(s_i,t_i)\ge z_K^2 h(v-u)^2 .
\end{equation}
\end{lemma}

\begin{proof}
For \(M\ge K\), estimates \eqref{eq:p} and \eqref{eq:decay} give
\[
 \sum_{i=M}^{L-1}\left|\log\frac{p(s_i)}{r}\right|
 \le C\left(r^{M-1}+\frac{n\xi}{\delta}\right).
\]
Every fixed factor converges by Lemma~\ref{lem:convergence}. The
bound on the sum of logarithms permits passage to the limit in the
product by taking \(n\to\infty\) and then \(M\to\infty\). Thus
\[
 \frac{u}{r^{L-1}}
 =\frac{e_K}{r^{K-1}}\prod_{i=K}^{L-1}\frac{p(s_i)}r
 \longrightarrow
 \frac{f_K}{r^{K-1}}\prod_{i=K}^{\infty}\frac{p(f_i/x_i)}r=A
\]
by \eqref{eq:amplitude}. Since \(z_L\to1\) and \(v\to0\) by
\eqref{eq:errors}, the terminal estimate follows from
\(z_L^4V(s_L)=r z_L^2 v^2+O(z_L v^3)\).

The identity
\[
 v-u=\sum_{i=K}^{L-1}\epsilon_i\prod_{j=i+1}^{L-1}p(s_j)
\]
is exact, with an empty product equal to one. Since \(p\le r\), the
sum of the squared multipliers of the \(\epsilon_i\) is at most
\(\sum_{\ell\ge0}r^{2\ell}=(1-r^2)^{-1}\). Using
\eqref{eq:quadratic} and Cauchy--Schwarz gives
\[
 \sum_{i=K}^{L-1}z_i^4 R(s_i,t_i)
 \ge \frac{z_K^2}{r}\sum_{i=K}^{L-1}\epsilon_i^2
 \ge z_K^2\frac{1-r^2}{r}(v-u)^2 .
\]
This proves \eqref{eq:cost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:profile} and~\ref{prop:upper} give all the
assertions except the lower bound in \eqref{eq:gap}. For the two
retained portions of Lemma~\ref{lem:two} write \(u_j,v_j\) for
the quantities in \eqref{eq:uv}, and set
\[
 g=n-L_1-L_2 .
\]
Here \(g\) counts all discarded edges and may be any nonnegative
integer. If \(g=0\), the terminal edges meet at the maximum of
height one and contribute \(2v_1v_2\) to \eqref{eq:decomposition}.
If \(g\ge1\), we discard all interactions between runs, even if the
terminal edges happen to meet. Every such interaction is nonnegative.

Fix \(0<\theta<x_K^2\). On both portions \(z_K^2\to x_K^2\),
and the terminal coefficient in \eqref{eq:transport} tends to \(r\).
Since \(\theta<1\), Lemma~\ref{lem:terminal} yields, for large \(n\),
\begin{equation}\label{eq:H}
 \begin{aligned}
 E&\ge\theta H_g,\\
 H_g&=\sum_{j=1}^2\bigl[h(v_j-u_j)^2+r v_j^2\bigr]
       +2\mathbf{1}_{\{g=0\}}v_1v_2 .
 \end{aligned}
\end{equation}
All residuals and terminal terms used here occur in the decomposition
\eqref{eq:run} of the original runs. In particular we have introduced
no first-edge term at a cut.

For \(g=0\), set \(w_1=v_1-u_1+r u_2\) and
\(w_2=v_2-u_2+r u_1\). Completing the square using \(h+r=r^{-1}\)
gives
\begin{align*}
 H_0&=2rh u_1u_2+(r^{-1}-1)(w_1^2+w_2^2)+(w_1+w_2)^2\\
    &\ge2rh u_1u_2 .
\end{align*}
This inequality holds for all terminal increments, regardless of
whether \(w_1=w_2=0\) is compatible with their positivity. For
\(g\ge1\) the two contributions separate, giving
\begin{align*}
 H_g&=hr^2(u_1^2+u_2^2)
        +r^{-1}\sum_{j=1}^2\bigl(v_j-(1-r^2)u_j\bigr)^2\\
    &\ge2hr^2 u_1u_2 .
\end{align*}
Since \(r^2\ge r^{1+g}\) for \(g\ge1\), in every case
\[
 H_g\ge 2h r^{1+g}u_1u_2 .
\]
The product \(u_1u_2\) accounts for the two lengths through their
sum. Indeed \(m=(L_1-1)+(L_2-1)+(1+g)\), so \eqref{eq:H} gives
\[
 \frac{E}{r^m}\ge
 2\theta h\frac{u_1}{r^{L_1-1}}\frac{u_2}{r^{L_2-1}} .
\]
Both normalized factors tend to \(A\) by \eqref{eq:transport}.
Dividing by \(D_n(y)\to2D\) yields
\[
 \liminf_{m\to\infty}\frac{q-q_m}{r^m}
 \ge \theta h\frac{A^2}{D}.
\]
Let \(\theta\uparrow x_K^2\) and then \(K\to\infty\).
As \(x_K\to1\), the result agrees with \eqref{eq:upper}, proving
\eqref{eq:gap}.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}